\pdfoutput=1
\documentclass[11pt]{article}
\usepackage[margin=1in]{geometry}
\usepackage[T1]{fontenc}
\usepackage{lmodern,microtype}
\usepackage{amsmath,amssymb,amsthm,mathtools}
\usepackage{mathrsfs}
\usepackage{booktabs,tabularx,array}
\usepackage{enumitem}
\usepackage{xcolor}
\usepackage[colorlinks=true,linkcolor=blue!50!black,citecolor=blue!50!black,urlcolor=blue!50!black,bookmarksnumbered=true]{hyperref}
\usepackage{bookmark}
\hypersetup{pdftitle={Overlap Lee--Yang zeros for signed Ising models},pdfauthor={Yan Ru Pei},pdfkeywords={Lee--Yang zeros, Ising model, replica overlap, outerplanar graphs, stable polynomials}}
\newtheoremstyle{plainc}{6pt plus 2pt}{6pt plus 2pt}{\itshape}{}{\bfseries}{.}{.5em}{}
\newtheoremstyle{definitionc}{6pt plus 2pt}{6pt plus 2pt}{\normalfont}{}{\bfseries}{.}{.5em}{}
\newtheoremstyle{remarkc}{6pt plus 2pt}{6pt plus 2pt}{\normalfont}{}{\itshape}{.}{.5em}{}
\theoremstyle{plainc}
\newtheorem{theorem}{Theorem}[section]
\newtheorem{proposition}[theorem]{Proposition}
\newtheorem{lemma}[theorem]{Lemma}

\newtheorem{innerlettered}{Theorem}
\newenvironment{lettered}[1]{\renewcommand\theinnerlettered{#1}\innerlettered}{\endinnerlettered}
\theoremstyle{definitionc}

\newtheorem*{definition*}{Definition}
\newtheorem*{conjecture}{Conjecture}
\theoremstyle{remarkc}

\newtheorem*{remark*}{Remark}
\numberwithin{equation}{section}
\newcommand{\R}{\mathbb R}
\newcommand{\CC}{\mathbb C}
\newcommand{\E}{\mathbb E}
\newcommand{\HH}{\mathbb H}
\newcommand{\jp}[1]{\langle #1\rangle}
\DeclareMathOperator{\Pf}{Pf}
\usepackage{url}
\makeatletter\g@addto@macro\UrlBreaks{\do\_\do\a\do\b\do\c\do\d\do\e\do\f\do\g\do\h\do\i\do\j\do\k\do\l\do\m\do\n\do\o\do\p\do\q\do\r\do\s\do\t\do\u\do\v\do\w\do\x\do\y\do\z\do\A\do\B\do\C\do\D\do\E\do\F\do\G\do\H\do\I\do\J\do\K\do\L\do\M\do\N\do\O\do\P\do\Q\do\R\do\S\do\T\do\U\do\V\do\W\do\X\do\Y\do\Z}\makeatother
\newcommand{\paperdoi}{10.5281/zenodo.24412008}
\makeatletter\g@addto@macro\bfseries{\boldmath}\makeatother
\setlist{itemsep=1pt,parsep=0pt,topsep=3pt}
\makeatletter
\renewcommand\paragraph{\@startsection{paragraph}{4}{\z@}{1.5ex \@plus .5ex \@minus .2ex}{-1em}{\normalfont\normalsize\bfseries}}
\makeatother

\title{Overlap Lee--Yang zeros for signed Ising models}
\author{Yan Ru Pei\\[0.3em]\small\href{mailto:yanrpei@gmail.com}{\texttt{yanrpei@gmail.com}}}
\date{November 2026\ifx\paperdoi\empty\else\\[0.3em]\small\href{https://doi.org/\paperdoi}{doi:\paperdoi}\fi}

\begin{document}
\maketitle

\begin{abstract}
For two independent replicas of a finite zero-field Ising model with real couplings, the overlap transform is zero-free when all overlap fields have positive real part on an outerplanar graph or on one face of a planar graph. The boundary determinant gives alternating even cumulants, a nonnegative Binder cumulant and a sub-Gaussian bound for weighted overlaps. The multivariate property holds for every choice of positive coupling magnitudes exactly when each block is outerplanar or a balanced \(K_4\). We give an exact four-vertex criterion and counterexamples among uniform high-temperature ferromagnets, at every positive temperature for uniform antiferromagnetic \(K_4\), and on a signed series-parallel graph.
\end{abstract}

\section{Statement of results}

Let \(G=(V,E)\) be finite and simple. The zero-field, free-boundary Gibbs probability is proportional to \(\exp(\sum_{xy\in E}J_{xy}\sigma_x\sigma_y)\) with real \(J_{xy}\) absorbing inverse temperature. Write \(\jp{\cdot}\) for Gibbs expectation, \(\sigma_A=\prod_{x\in A}\sigma_x\), and \(s_x=\sigma_x\tau_x\) for the overlap of two independent replicas. For \(U\subseteq V\) put
\begin{equation}\label{eq:transform}
  M_U(\lambda)=\E\exp\Bigl(\sum_{x\in U}\lambda_x s_x\Bigr),\qquad
  P_U(\zeta)=\sum_{A\subseteq U}\jp{\sigma_A}^{2}\prod_{x\in A}\zeta_x.
\end{equation}
Independence gives \(M_U(\lambda)=\prod_{x\in U}\cosh\lambda_x\,P_U(\tanh\lambda)\), with the apparent poles removed. A single-replica flip gives \(s\overset{\mathrm{law}}=-s\), so only even \(A\) contribute.

In a circular planar pair \((G,U)\), a new vertex joined to \(U\) can be embedded with its incident edges in the prescribed cyclic order. This covers all vertices of an outerplanar graph and the vertices on any one face of a planar graph.

\begin{lettered}{A}\label{thm:A}
Let \((G,U)\) be circular planar. Index a real skew-symmetric matrix \(C\) on \(U\) in the admissible order by \(C_{ab}=\jp{\sigma_a\sigma_b}\) for \(a<b\). For every choice of real \(J\),
\begin{equation}\label{eq:det}
  \jp{\sigma_A}^2=\det C_A\quad(A\subseteq U),\qquad
  P_U(\zeta)=\det(I+D_\zeta C),\quad D_\zeta=\operatorname{diag}(\zeta).
\end{equation}
In particular \(M_U(\lambda)\ne0\) if \(\Re\lambda_x>0\) for all \(x\in U\).

For every positive weight vector \(w\) on \(U\), all zeros of \(t\mapsto\E e^{tQ_w}\), \(Q_w=\sum_{x\in U}w_xs_x\), are purely imaginary. Its odd cumulants vanish, and for \(m\ge1\) and real \(t\),
\begin{equation}\label{eq:bounds}
 (-1)^{m-1}\kappa_{2m}(Q_w)\ge0,\qquad
 \E Q_w^4\le3(\E Q_w^2)^2,\qquad
 \E e^{tQ_w}\le \exp\!\bigl(t^2\E Q_w^2/2\bigr).
\end{equation}
For nonempty \(U\) the normalized Binder cumulant \(1-\E Q_w^4/[3(\E Q_w^2)^2]\) is nonnegative.
\end{lettered}

For \(U=V\), call the field condition in Theorem~\ref{thm:A} \emph{multivariate overlap Lee--Yang}. Call the imaginary-zero condition for \(Q_{\mathbf 1}\) \emph{unit-weight overlap Lee--Yang}. For a signed graph \((G,\Sigma)\) the prescribed signs are \(\Sigma_e\in\{+1,-1\}\) and \(J_e=\Sigma_e K_e\) with \(K_e>0\). A signing is balanced if every cycle has positive sign product, equivalently if vertex sign switches can make all edges positive. A block is a maximal 2-connected subgraph, with bridges and isolated vertices included as blocks.

\begin{lettered}{B}\label{thm:B}
For a finite signed graph the following are equivalent.
\begin{enumerate}[label=\textup{(\roman*)}]
\item Multivariate overlap Lee--Yang holds for every positive choice of coupling magnitudes.
\item For every positive choice of magnitudes and every positive integer weight vector \(w\), the transform of \(Q_w\) has only imaginary zeros. Equivalently one may use every positive real weight vector.
\item Unit-weight overlap Lee--Yang holds for every signed graph obtained by attaching finitely many pendant vertices and for every positive choice of magnitudes.
\item Every block is outerplanar or is a \(K_4\) with balanced signing.
\end{enumerate}
For an individual four-vertex sample, let \(m_{ij}=|\jp{\sigma_i\sigma_j}|\), \(m_4=|\jp{\sigma_0\sigma_1\sigma_2\sigma_3}|\) and let \(\pi_1,\pi_2,\pi_3\) be the three products \(m_{ij}m_{kl}\) across complementary pairs. The multivariate property holds exactly when each of \(\pi_1,\pi_2,\pi_3,m_4\) is at most the sum of the other three. The unit-weight condition is \(\sum_{i<j}m_{ij}^2\ge 2m_4\).
\end{lettered}

Ba\~nos et al.~\cite{banos} studied overlap-field zeros numerically in the three-dimensional Edwards--Anderson model by locating zeros along the imaginary-field line. In the planar boundary setting, Lis's determinantal law~\cite[Theorem 11]{lis} gives a route to control zeros off that line. Sections~\ref{sec:boundary} and~\ref{sec:operations} give the boundary argument and the behavior under graph operations. Sections~\ref{sec:four}--\ref{sec:blocks} derive the four-vertex criterion, exhibit the obstructions and prove the block characterization. The final section states the conjecture for the fair-sign average.

\section{Boundary Pfaffians and the overlap transform}\label{sec:boundary}

For the one-face case, choose one incident corner per marked vertex on the boundary walk. Drawing the added vertex and its edges in the face gives the admissible order. For a face incident to disconnected components, one takes the marks component by component, using disjoint sectors at the added vertex.

For \(B\subseteq V\) and independent complex edge variables \(t_e\), write
\[
  Z_B(t)=\sum_{\substack{F\subseteq E\\\partial F=B}}\prod_{e\in F}t_e,
\]
where \(\partial F\) consists of the vertices of odd degree in \(F\). With \(t_e=\tanh J_e\) the spin expansion gives \(\jp{\sigma_B}=Z_B/Z_\varnothing\) and \(Z_\varnothing=Z_G/(2^{|V|}\prod_e\cosh J_e)>0\), where \(Z_G\) is the Gibbs normalizer.

\begin{proposition}[Boundary Pfaffian recursion]\label{prop:pfaff}
For a circular planar pair and an even nonempty \(A=\{a_1,\ldots,a_{2k}\}\subseteq U\) in the induced order,
\begin{equation}\label{eq:pfrec}
 Z_\varnothing Z_A
   =\sum_{j=2}^{2k}(-1)^j Z_{\{a_1,a_j\}}Z_{A\setminus\{a_1,a_j\}} .
\end{equation}
The identity holds for arbitrary complex edge weights. If \(Z_\varnothing\ne0\), it implies \(Z_A/Z_\varnothing=\Pf(C_A)\) with \(C_{ab}=Z_{\{a,b\}}/Z_\varnothing\) above the diagonal.
\end{proposition}

This is the Groeneveld--Boel--Kasteleyn identity~\cite{gbk}, also stated by Aizenman, Duminil-Copin, Tassion and Warzel~\cite[Theorem 1.1]{adtw} and Lis~\cite[Corollary 10]{lis}. The polynomial proof records why the edge signs are unrestricted.

\begin{proof}
The apex embedding prevents disjoint paths between alternating boundary marks \(a,b,c,d\). A path from \(a\) to \(c\) plus the two apex edges forms a Jordan curve, and the apex edges to \(b\) and \(d\) depart on opposite sides.

Expand \(Z_{B_1}Z_{B_2}\) for \(B_1\triangle B_2=A\). Group edge-set pairs by \(H=F_1\triangle F_2\) and \(D=F_1\cap F_2\). Write \(t^H=\prod_{e\in H}t_e\) and \(X=\partial D\). All pairs in the group have the same monomial \(t^H(t^D)^2\). The group size is the number of \(S\subseteq H\) with \(\partial S=B_1\triangle X\), by taking \(F_1=D\cup S\) and \(F_2=D\cup(H\setminus S)\). This number is the kernel size of the mod-two incidence map of \(H\) if the target is even on every component, and zero otherwise. The kernel size is \(2^{|H|-|V|+\#\mathrm{comp}(H)}\).

The marks of \(A=\partial H\) in any component occur in an even number. Between consecutive marks of that component, any other component with a mark in the gap has all of its marks in the gap, by the alternating-path observation. Hence the indices of the marks in each component alternate in parity. On the right of \eqref{eq:pfrec}, feasibility of \(S\) requires the component parity of \(X\) to equal that of \(\{a_1,a_j\}\). If the parity of \(X\) is zero, the admissible \(j\)'s are the indices of the component of \(a_1\) excluding \(1\), and \(\sum_j(-1)^j=1\). If the parity is supported on the component of \(a_1\) and exactly one other component, the second component supplies all admissible indices and their signs sum to zero. Every other parity gives no admissible index. This matches the coefficient from \(B_1=\varnothing\) on the left. Division by \(Z_\varnothing^2\) gives the first-row Pfaffian recursion, with the empty Pfaffian equal to one.
\end{proof}

For even \(A\), squaring this Pfaffian gives \(\det C_A\). For odd \(A\), spin-flip symmetry and odd skew-symmetry give zero on both sides. The principal-minor expansion of \(\det(I+D_\zeta C)\) gives the second identity in \eqref{eq:det}. This determinant is a generating-function form of Lis's boundary law~\cite[Theorem 11]{lis}. In the notation of that theorem, the squared boundary variables \(\phi_x^2=(1+s_x)/2\) and \(\widetilde\phi_x^2=(1-s_x)/2\) are the indicators of the two overlap values. Their products determine the joint law of \(s\) on \(U\).

Let \(\HH=\{z\in\CC:\Re z>0\}\). For \(\zeta\in\HH^U\), \(\Re(1/\zeta_x)>0\) in every coordinate and the skew matrix has purely imaginary quadratic form. Thus for nonzero \(v\),
\[
 \Re\bigl(v^*(D_\zeta^{-1}+C)v\bigr)
       =\sum_{x\in U}|v_x|^2\Re(1/\zeta_x)>0 .
\]
This is the skew-Hermitian determinant argument, also given after Lemma 4.1 in Brändén~\cite{branden}. It makes \(D_\zeta^{-1}+C\) invertible and gives \(P_U(\zeta)\ne0\). Since tanh maps the right half-plane into itself and cosh is nonzero there, the field assertion of Theorem~\ref{thm:A} follows.

\subsection{One-variable consequences}

Set \(\lambda_x=w_xt\). This proves absence of zeros for \(\Re t>0\), and \(s\mapsto-s\) gives the other half-plane. For unit weights let \(\pm i\mu_j\), \(1\le j\le r\), be the nonzero eigenvalues of \(C\) with \(\mu_j>0\). Pairing the eigenvalues gives
\[
 \E e^{tQ_{\mathbf 1}}=\cosh^{|U|-2r} t
 \prod_{j=1}^r \frac{(1+\mu_j^2)\cosh(2t)+(1-\mu_j^2)}{2}.
\]
In general a factor in this product need not be a probability transform since \(\mu_j\) can exceed one.

For completeness, the Lee--Yang cumulant implications of Newman~\cite[Proposition 2 and Theorems 3--4]{newman} follow directly here. For a bounded symmetric random variable \(X\), its transform is entire of exponential type. If all its zeros are \(\pm i y_k\), \(y_k>0\) indexed with multiplicity, Hadamard factorization gives \(\sum_k y_k^{-2}<\infty\). Pairing the opposite zeros cancels the elementary exponential factors. The remaining linear exponential is constant by evenness and is one by normalization at zero. Hence
\[
 \E e^{tX}=\prod_k(1+t^2/y_k^2),\qquad
 \kappa_{2m}(X)=(-1)^{m-1}\,2(2m-1)!\sum_k y_k^{-2m}.
\]
The \(m=2\) formula gives the fourth-moment bound, and \(\log(1+x)\le x\) with the \(m=1\) formula gives \(\log\E e^{tX}\le t^2\E X^2/2\) for real \(t\). Applying this to \(Q_w\) yields \eqref{eq:bounds}, with
\[
 \E Q_w^2=\sum_{x\in U}w_x^2+
     2\sum_{a<b}w_a w_b\jp{\sigma_a\sigma_b}^{2}.
\]
It is positive when \(U\ne\varnothing\). This proves the rest of Theorem~\ref{thm:A}.

\section{Stability, limits and vertex gluing}\label{sec:operations}

In this section omit the subscript \(V\) from \(M_V\) and \(P_V\). The multivariate field property is equivalent to zero-freeness of \(P\) on \(\HH^V\). To see the converse to the immediate implication, let \(\mu\) be the law of \(s\), \(z_x=e^{-2\lambda_x}\), and define
\[
 F(z)=\sum_s \mu(s)\prod_{x:s_x=-1}z_x,\qquad
 M(\lambda)=e^{\sum_x\lambda_x}F(z).
\]
The field property gives zero-freeness on the product of punctured unit disks. For any set of coordinates put equal to zero, approximate these zeros by points in the punctured disks. The limiting polynomial in the other coordinates has constant term \(\mu(s\equiv+1)=\sum_\sigma\pi(\sigma)^2>0\), where \(\pi\) is the Gibbs probability. Thus the limit has no zeros on the remaining punctured disks by Hurwitz's theorem. The all-zero point also has positive value. Finally,
\[
 F(z)=\prod_x\frac{1+z_x}{2}\,
 P\!\left(\left(\frac{1-z_x}{1+z_x}\right)_{x\in V}\right)
\]
makes the equivalence precise. Rotation gives the ordinary real stability test for \(g(x)=P(-ix)\), a real multi-affine polynomial. Here stability means nonvanishing when every argument has positive imaginary part.

For unit weights set
\begin{equation}\label{eq:poly}
 p(y)=\sum_{k\ge0}S_{2k}y^k,\qquad
 S_{2k}=\sum_{|A|=2k}\jp{\sigma_A}^2,\qquad
 M(t,\ldots,t)=\cosh^{|V|}(t)\,p(\tanh^2 t).
\end{equation}
Unit-weight overlap Lee--Yang is equivalent to real-rootedness of \(p\). Its constant term is one, so any real root is negative by nonnegativity of the coefficients. Square roots of a negative number are purely imaginary, whereas a nonreal root has a square root in \(\HH\setminus\{1\}\). The latter set is the image of \(\HH\) under tanh. Thus a nonreal root produces a zero off the imaginary axis. In the real-rooted case, zeros arising at poles in the expression \eqref{eq:poly} also lie on the imaginary axis.

\begin{lemma}\label{lem:limits}
The multivariate property persists under edge deletion when the magnitude on that edge tends to zero through samples having the property. It persists under contraction when a positive coupling tends to infinity through samples having the property. With fixed overlap weights, the corresponding deletion limit preserves the imaginary-zero property, and contraction preserves it with the two weights added.
\end{lemma}
\begin{proof}
At zero coupling the Gibbs weights are those of the deletion. At positive infinite coupling only configurations with aligned endpoints survive in each replica, and their weights after normalization are precisely those of the contracted system. Both endpoint fields couple to the same overlap spin in the limit and therefore add. In the multivariate test one can take half the merged field on each endpoint. The transforms converge locally uniformly as finite sums of exponentials with convergent coefficients, and have positive limits at all real arguments. Thus Hurwitz applies, using reflection for the one-variable case. For the multivariate form of Hurwitz, one can restrict to a complex line through a proposed zero along which the limiting function is nonzero as a germ.
\end{proof}

Switching both replicas at a vertex leaves the overlap unchanged. This permits contraction of an edge of either sign by switching it positive first. In a contraction one can retain parallel interactions separately. An isolated vertex contributes a factor \(\cosh\lambda_x\). Consequently the multivariate property for all magnitudes is closed under signed minors. The unit-weight property for all magnitudes is closed under subgraphs, and the contraction limit yields the stated weight addition.

\begin{lemma}\label{lem:glue}
The multivariate property is preserved when two samples are joined at one vertex.
\end{lemma}
\begin{proof}
Identify vertices \(v_1\) and \(v_2\) as \(v\), and write the two overlap polynomials as \(P_i=a_i+\zeta_{v_i}b_i\). Conditioning on the common spin makes the two sides independent and its marginal uniform. For \(A_i\subseteq V_i\setminus\{v_i\}\), the conditional single-replica moment in side \(i\) given \(\sigma_v=\eta\) is
\(\eta^{|A_i|}\jp{\sigma_{A_i}\sigma_{v_i}^{|A_i|}}_i\).
Thus an even total parity picks \(a_1a_2+b_1b_2\) when \(v\) is omitted and \(a_1b_2+b_1a_2\) when \(v\) is included. The resulting polynomial is
\[
 P=a_1a_2+b_1b_2+\zeta_v(a_1b_2+b_1a_2).
\]
Fix all variables other than \(\zeta_v\) in \(\HH\). Taking the \(v_i\)-variable to zero gives \(a_i\ne0\) by Hurwitz since \(a_i(0)=1\). For \(r_i=b_i/a_i\), the absence of a root of \(1+\zeta r_i\) in \(\HH\) implies \(\Re r_i\ge0\). If \(r_1+r_2=0\), then \(r_1\) is purely imaginary and \(1+r_1r_2=1-r_1^2\ne0\). Otherwise the candidate root is \(-R\) for \(R=(1+r_1r_2)/(r_1+r_2)\). Set \(c(r)=(1-r)/(1+r)\). Since \(1+R=(1+r_1)(1+r_2)/(r_1+r_2)\) is nonzero,
\[
 c(R)=-c(r_1)c(r_2),\qquad |c(R)|\le1 .
\]
Hence \(\Re R\ge0\), and the candidate root lies outside \(\HH\).
\end{proof}

\begin{proposition}\label{prop:weights}
For a fixed sample, multivariate overlap Lee--Yang is equivalent to the imaginary-zero property of \(Q_w\) for every positive real \(w\) and to the same property tested at every positive integer \(w\). It is also equivalent to unit-weight overlap Lee--Yang after any finite collection of pendant attachments with arbitrary real couplings on the new edges.
\end{proposition}
\begin{proof}
An edge has the multivariate property by Theorem~\ref{thm:A}. Lemma~\ref{lem:glue} therefore gives the implication from the multivariate property to arbitrary pendant attachments. Attach \(w_x-1\) leaves at \(x\) and send their positive couplings to infinity to obtain the positive integer weight test by Lemma~\ref{lem:limits}. Scaling the parameter gives the test for positive rational weights, and Hurwitz and symmetry extend it to positive real weights.

For the remaining implication assume the test for every positive real weight vector and fix a positive vector \(w\) with rationally independent coordinates. Given \(\beta\in\R^V\), Kronecker's theorem gives \(\theta_k\in\R\) with \(\theta_k w\to\beta\) modulo \(2\pi\) in each coordinate. The functions \(t\mapsto M((t+i\theta_k)w)\) are zero-free on \(\HH\). Their limit is \(t\mapsto M(tw+i\beta)\) by periodicity and local uniform convergence. On the positive real ray its leading exponential is contributed uniquely by \(s\equiv+1\), with nonzero coefficient \(\mu(s\equiv+1)e^{i\sum_x\beta_x}\). Hurwitz gives zero-freeness on \(\HH\). Approximate any positive vector \(\rho\) by such vectors \(w\). The limiting function \(t\mapsto M(t\rho+i\beta)\) has the same nonzero leading coefficient, so Hurwitz applies again. Evaluation at \(t=1\) gives \(M(\rho+i\beta)\ne0\).
\end{proof}

\section{Four-vertex samples}\label{sec:four}

For a nonzero, real, multi-affine polynomial \(f\), Brändén's criterion~\cite[Theorem 5.6]{branden} says that \(f\) is stable exactly when
\[
 \Delta_{ij} f(x)=(\partial_i f)(x)(\partial_j f)(x)
                   -f(x)(\partial_i\partial_j f)(x)\ge0
    \quad\text{for all real }x\text{ and all }i\ne j.
\]
The diagonal inequalities in the stated criterion are automatic. In the overlap application \(g(0)=1\).

Let \(c_{ij}=m_{ij}^2\), \(c_4=m_4^2\) and label the paired products \(\pi_1=m_{01}m_{23}\), \(\pi_2=m_{02}m_{13}\), \(\pi_3=m_{03}m_{12}\). In the four-vertex polynomial, \(g=1-\sum c_{ij}x_ix_j+c_4x_0x_1x_2x_3\). Direct expansion gives
\[
 \Delta_{01}g=c_{01}+c_{02}c_{12}x_2^2+c_{03}c_{13}x_3^2
          +\gamma x_2x_3+c_{23}c_4x_2^2x_3^2,\qquad
 \gamma=\pi_2^2+\pi_3^2-\pi_1^2-m_4^2 .
\]
At fixed \(|x_2x_3|=\nu\), the infimum of the two square terms is \(2\pi_2\pi_3\nu\) by the arithmetic--geometric mean inequality. If one square coefficient vanishes and \(\nu>0\), the infimum follows by sending the coordinate of the other square term to zero while maintaining the product. Choose the sign of \(x_2x_3\) that minimizes the cross term. Then \(\Delta_{01}g\ge0\) for all real \(x_2,x_3\) exactly when the quadratic
\[
 c_{01}+(2\pi_2\pi_3-|\gamma|)\nu+c_{23}c_4\nu^2
\]
is nonnegative on \(\nu\ge0\). For nonnegative constant and leading coefficients \(c,d\), the middle coefficient must be at least \(-2\sqrt{cd}\), including when \(c\) or \(d\) vanishes. Therefore the condition is \(|\gamma|\le 2\pi_2\pi_3+2\pi_1m_4\), or equivalently
\[
     |\pi_2-\pi_3|\le\pi_1+m_4,\qquad
     |\pi_1-m_4|\le\pi_2+\pi_3 .
\]
These are the four polygon inequalities. They are invariant under relabeling and therefore test every pair in Brändén's criterion. For unit weights, \eqref{eq:poly} is a quadratic with \(S_2=\sum_{i<j}m_{ij}^2\) and \(S_4=m_4^2\). The discriminant test gives the claimed criterion, with the linear and constant cases included.

For a ferromagnetic sample on four vertices, the Griffiths inequalities~\cite{griffiths} make the correlations nonnegative and give \(\pi_i\le m_4\) for each pairing. The zero-field Lebowitz inequality~\cite[(2.3), (2.5a)]{lebowitz} gives \(m_4\le\pi_1+\pi_2+\pi_3\). This proves the multivariate property for the balanced \(K_4\), since a switch makes its couplings positive.

\section{Explicit failures}\label{sec:failures}

All couplings in the following samples are specified either as real \(J_e\) or as \(t_e=\tanh J_e\). The rational certificates use an integer sum for \(t_e=p_e/q_e\) with \(q_e>0\),
\begin{equation}\label{eq:integers}
 N_A=\sum_{\sigma\in\{\pm1\}^{V}}\sigma_A
     \prod_{ij\in E}(q_{ij}+p_{ij}\sigma_i\sigma_j),
 \qquad \jp{\sigma_A}=N_A/N_\varnothing .
\end{equation}
This follows by expanding the Gibbs weights and cancelling their common factors. We use \eqref{eq:integers} in the four-vertex and multivariate tests or in \eqref{eq:poly}. A negative quadratic discriminant or a negative real Rayleigh difference gives a strict obstruction.

\subsection{Unbalanced signings of the complete graph on four vertices}

On \(K_4\) with every \(t_e=-t\), \(0<t<1\), summing subgraphs by boundary gives
\begin{align*}
 Z_\varnothing&=(1-t)^2(1+2t+3t^2),\\
 Z_{\{0,1\}}&=-t(1-t)^2(1+t^2),\\
 Z_V&=t^2(1-t)^2(3+2t+t^2).
\end{align*}
The unit-weight criterion in Theorem~\ref{thm:B} would require \(3 Z_{\{0,1\}}^2\ge Z_VZ_\varnothing\). Instead the difference is \(-8t^3(1-t)^4(1+t+t^2)\), strictly negative at every positive temperature for the equal antiferromagnetic couplings.

On \(K_4\) with \(t_{01}=-1/2\), \(t_{23}=1/4\) and the four cross edges of weight \(1/10\), \eqref{eq:integers} gives
\[
 \pi_1=\frac{98384851}{788203808},\quad
 \pi_2=\pi_3=\frac{6375625}{1576407616},\quad
 m_4=\frac{8801}{79408},\qquad
 \pi_1-\pi_2-\pi_3-m_4=\frac{1162625}{197050952}>0.
\]
Thus one negative edge suffices to violate the multivariate property at this choice of magnitudes. The unit-weight test passes for this particular sample.

\subsection{Two signings of the complete bipartite graph on five vertices}

For \(K_{2,3}\) put the hubs at \(0,1\) and use the edge order \(02,03,04,12,13,14\). With weights
\[
   (-1/2,\ 3/10,\ 1/5,\ 13/20,\ 2/5,\ 3/20),
\]
equation \eqref{eq:integers} gives
\(\Delta_{24}g=-728897376607535372/51154900517568185<0\) at \(x_0=x_1=x_3=-8\). This obstructs the multivariate property for the signing with one negative edge.

For the uniform ferromagnet write \(c=\cosh(2J)\), \(T=\tanh(2J)\) and \(p_+=c^3/(1+c^3)\). The hubs agree with probability \(p_+\). Conditioned on their spins, the three middle spins are independent, with mean \(T\) times the common hub spin in the agreement sector and zero mean otherwise. The hub-pair, hub-middle and middle-pair expectations are
\[
   r=2p_+-1,\qquad u=p_+T,\qquad v=p_+T^2.
\]
The four-spin expectations are \(v\) for a pair of hubs and a pair of middles, and \(b=p_+T^3\) for one hub and three middles. Hence
\[
   S_2=r^2+6u^2+3v^2,\qquad S_4=3v^2+2b^2 .
\]
Expanding at zero coupling gives \(S_2^2-4S_4=-12J^4+O(J^6)\). An explicit interval follows by setting \(d=c-1\), using \(T^2=(c^2-1)/c^2\) and expanding
\[
 (1+c^3)^4(S_2^2-4S_4)=d^2 L(d).
\]
The coefficients of \(L\), in ascending order, are
\[
 (-48,392,4713,16884,32532,38928,30408,15600,5088,960,80).
\]
Thus \(L\) is strictly increasing on \(d\ge0\) and \(L(627/10000)<0\). Since \(\cosh(0.352)<1.0627\) by the cosh series, the discriminant is negative throughout \(0<J<0.176\). Its positive-coupling crossing is approximately \(J=0.17636\).

\subsection{The ferromagnetic complete graph on five vertices}

On uniform \(K_5\) let \(x=e^{4J}\). Grouping configurations by absolute magnetization \(5,3,1\) gives relative weights \(x^3,5x,10\). The conditional pair means in these groups are \(1,1/5,-1/5\), and the conditional four-spin means are \(1,-3/5,1/5\). Consequently
\[
 m_2=\frac{x^3+x-2}{x^3+5x+10},\qquad
 m_4=\frac{x^3-3x+2}{x^3+5x+10},\qquad
 p(y)=1+10m_2^2 y+5m_4^2 y^2.
\]
Here \(m_2\) is the common two-point function. The requirement \(m_4\le\sqrt5\,m_2^2\) fails at small positive \(J\), since \(m_4/m_2^2\to3\). For \(x>1\) the discriminant has the sign of the polynomial
\[
 H(x)=x^8+4x^7+14x^6+20x^5+25x^4-80x^2-160x-80.
\]
Indeed, after cancelling \((x-1)^4\), the numerator of \(5m_2^4-m_4^2\) reduces to \(4H(x)\). The coefficient sign pattern gives one positive root by Descartes's rule, and the exact signs \(H(14783/10000)<0<H(14784/10000)\) bracket it. The exponential series gives \(e^{0.3908}<14783/10000\), so failure holds for \(0<J<0.0977\). The positive-coupling crossing is approximately \(J=0.097737\).

\subsection{A unit-weight signed series-parallel failure}

Use \(K_{2,3}\) in the same edge order but with weights
\[
 (-1/2,\ 3/10,\ 9/50,\ 13/20,\ 19/50,\ 3/20).
\]
Attach vertex \(5\) at vertex \(2\) with \(t_{25}=4/5\). Equation \eqref{eq:integers} gives a positive multiple of \(p\) with coefficients in ascending order
\begin{equation}\label{eq:cubic}
 (9163333060090000,\ 16198188455130361,\ 1300566644749184,\ 38266596000000).
\end{equation}
For \(a y^3+b y^2+c y+d\), the discriminant is
\(b^2c^2-4ac^3-4b^3d-27a^2d^2+18abcd\).
Substitution of \eqref{eq:cubic} gives a negative integer, hence one real root and a nonreal conjugate pair. The discriminant is also negative for the pendant strengths \(9/10\) and \(99/100\).

The same base sample before attachment has a quadratic proportional to \(p\) with coefficients \((73306664480720,56263443482349,675524992880)\) in ascending order. Its discriminant is positive. This gives a fixed sample that satisfies the unit-weight property and loses it upon adjoining a single pendant. The graph of the six-vertex example is series-parallel because \(K_{2,3}\) consists of three two-edge paths in parallel and adding a leaf preserves the series-parallel condition (equivalently, absence of a \(K_4\) minor).

\section{Proof of the block characterization}\label{sec:blocks}

A 2-connected simple graph that is neither outerplanar nor \(K_4\) contains a subdivision of \(K_{2,3}\). Indeed, by Chartrand and Harary~\cite[Theorem 1]{chartrand} it contains a subdivision of \(K_4\) or \(K_{2,3}\). In a proper \(K_4\) subdivision choose a lengthened branch path. The two paths between its endpoints through the remaining branch vertices, together with this branch path, are three internally disjoint paths of length at least two. If the graph contains a literal \(K_4\) and a vertex outside it, 2-connectivity gives two internally disjoint paths from that vertex to distinct vertices \(u,v\) of the \(K_4\), with no other vertices in the \(K_4\). Together they supply the third path alongside the two length-two paths through the other \(K_4\) vertices. This proves the assertion.

A signing on \(K_4\) has an even number of negative triangles since each edge occurs twice among them. Normalize a star at one vertex by switches. The triangle signs through that vertex then determine the whole signing. Up to permutation and switching, zero, two or four negative triangles correspond respectively to the positive signing, one negative edge and the all-negative signing. For the middle case, each pair of triangles has a common edge, and a single negative edge gives exactly those two negative triangles. On \(K_{2,3}\), the three hub-to-hub path products determine the cycle signs, and are defined up to common reversal and permutation. Up to these operations they are all equal, yielding the balanced class, or one differs, yielding the class with one negative edge.

The first three conditions of Theorem~\ref{thm:B} are equivalent by Proposition~\ref{prop:weights} for each choice of magnitudes. For sufficiency of the block condition, every outerplanar block has the multivariate property by Theorem~\ref{thm:A}, and every balanced \(K_4\) has it by the four-vertex criterion. Join the blocks at their cut vertices via Lemma~\ref{lem:glue}. Disconnected components give a product of transforms.

Conversely, the property for all magnitudes descends to each block by Lemma~\ref{lem:limits}. A nonouterplanar block equal to \(K_4\) must be balanced by the two complete-graph obstructions in Section~\ref{sec:failures}. Any other nonouterplanar block contains a \(K_{2,3}\) subdivision. Delete edges outside the subdivision and contract along its three paths, leaving one interior vertex per path. This produces a signed \(K_{2,3}\) that would still have the property for every magnitude. The two sign classes both have explicit failures in Section~\ref{sec:failures}. This completes the proof of Theorem~\ref{thm:B}.

\section{The fair-sign average}

Let \(J_e=\epsilon_e K_e\) with fixed positive magnitudes and independent uniform signs. The disorder average is taken over the normalized overlap laws of the samples. Write \(\overline S_{2k}=\E_\epsilon S_{2k}\) for the averaged coefficients from \eqref{eq:poly}.

\begin{conjecture}[Averaged overlap Lee--Yang]
For every finite graph and every choice of magnitudes, the unit-weight averaged overlap transform \(\E_\epsilon\E(e^{tQ_{\mathbf 1}}\mid\epsilon)\) has only imaginary zeros. Equivalently \(\sum_k\overline S_{2k}(-x)^k\) has only positive real roots.
\end{conjecture}

The numerical tests used the sign average tilted by \(Z_G(J)^n\), normalized by \(\E_\epsilon Z_G(J)^n\). The fair-sign conjecture is \(n=0\). A sweep of 95 graph-and-magnitude cases, with 4--9 vertices including the \(3\times3\) grid, enumerated all signs and tested real-rootedness numerically. It found no failure at \(n=0,1,2\), and the largest averaged fourth-to-second-moment ratio at \(n=0\) was about \(2.656\). A separate high-temperature check used uniform magnitudes in \(0.02\)--\(0.15\) on \(K_4,K_5,K_6,K_{2,3},K_{3,3}\) and again found no failure at those three tilts. On the tested tilt grids failures, when present, occupied an initial segment at negative \(n\). The low-temperature sweeps on \(K_4\), \(K_5\) and the wheel with a 5-cycle rim suggest a threshold of order \(1/K\) in magnitude for uniform coupling scale \(K\).

A de Bruijn--Newman analogue uses the quadratic tilt of the fair-sign overlap law \(\rho\). Its Fourier transform becomes \(\int e^{bq^2+izq}\,\rho(dq)\), a backward heat deformation in \(b\). The real-zero region is upward closed in \(b\) by the classical real-zero preservation for this deformation~\cite{newmanwu}. The averaged conjecture asks whether it contains \(b=0\). Monotonicity in the partition-function tilt \(n\) remains a numerical observation.

\end{document}